\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{enumitem,fancyhdr}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=teal!65!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdfauthor={David Ganz},pdftitle={Three Slices Suffice for Scheme Universality in Tensor Border Rank},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Br}{\mathcal B}
\newcommand{\Ca}{\mathcal C}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\brank}{brank}
\DeclareMathOperator{\Spec}{Spec}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aff}{\mathbb A}
\setlist{itemsep=2pt,topsep=5pt}
\allowdisplaybreaks[2]
\title{\vspace{-1.7em}Three Slices Suffice for Scheme Universality\\ in Tensor Border Rank}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle\vspace{-1.3em}
\begin{abstract}
Every affine scheme of finite type over a field occurs as an affine-linear section of the reduced border-rank-at-most-$r$ cone in format $3\times r\times r$. The same section of the border cactus cone gives the same scheme. Three is the least possible number of slices at this threshold. For equations given by an algebraic branching program, the construction keeps the original variables and has matrix size linear in the program size. The first slice is upper unitriangular and the other two are constant. All solutions lie in one orbit under simultaneous left and right matrix operations, and all nonsolutions lie in a second orbit. Ordinary rank and geometric border rank equal $r$ on the first orbit and $r+1$ on the second.

The proof recovers the output polynomials as entries of a Strassen commutator. A polynomial change of basis gives the reverse ideal inclusion, preserving nilpotents. On lines with a generically invertible first slice we realize exactly the finite subschemes of length at most $r+1$ for $r\ge2$. With the other two slices constant, the sharp bound is $r-1$. We also determine the ranks of a symmetric doubling in every characteristic.
\end{abstract}
\tableofcontents

\section{Introduction}

How much geometry can occur in a family of tensors taking just two values up to equivalence? Consider three matrices of the same size. We allow the same invertible row and column operations on all three, keeping their order fixed. Even when the first matrix is always invertible and the last two never vary, the parameters giving the smaller rank can carry an arbitrary affine scheme of finite type.

Write $E_{ij}$ for a matrix unit. Consider the triple
\[
 A=\begin{pmatrix}1&-x&0\\0&1&-x\\0&0&1\end{pmatrix},
 \qquad B=E_{11},\qquad C=E_{33}.
\]
The unique parameter of border rank three is a double point. The commutator $BA^{-1}C-CA^{-1}B=x^2E_{13}$ detects the path from $1$ to $3$. We will see why every equation restricts to a multiple of $x^2$, and how to encode many equations at once.

\subsection{Statements}

Let $K$ be any field and $k$ an algebraic closure. For triples of $r\times r$ matrices, let $\Br_r$ denote the reduced geometric cone of tensors of border rank at most $r$. Let $\Ca_r$ denote the reduced geometric closure of the union of the affine cones over spans of schemes of length at most $r$ on the Segre variety. We call the associated minimum length after taking closure the \emph{border cactus rank}. In particular $\Br_r\subseteq\Ca_r$. For a map $\Phi$ we write $\Phi^*I$ for the ideal generated by the restrictions of elements of $I$.

An algebraic branching program computes polynomials by summing products of affine-linear labels along paths in a directed acyclic graph. We use a common source and several outputs. Size counts vertices, edges, variables, outputs and the written terms in the labels.

\begin{theorem}[Three slices and two orbits]\label{thm:main}
Let $f=(f_1,\ldots,f_b)$ be computed by a branching program of size $s$ with $b\geq 1$, and put $J=(f_1,\ldots,f_b)\subseteq K[x_1,\ldots,x_n]$. There are $r=O(s+1)$ and an affine-linear closed embedding
\[
 \Phi\colon\Aff^n_K\longrightarrow K^3\otimes K^r\otimes K^r,\qquad
 x\longmapsto (A(x),B,C)
\]
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A$ is upper unitriangular. The constant matrices $B,C$ are diagonal projectors of ranks $1,b$ with disjoint supports. All tensors are concise, meaning that the three flattenings have full respective ranks $3,r,r$.
\item The scheme-theoretic inverse images satisfy
\[
 \Phi^*I(\Br_r)=\Phi^*I(\Ca_r)=J k[x_1,\ldots,x_n].
\]
The equality descends to $K$. Modulo $J$ the triple is equivalent to a fixed diagonal triple by polynomial invertible matrix operations.
\item For every field extension $F/K$ the solutions in $F^n$ map into a single $\GL_r(F)\times\GL_r(F)$ orbit, and the nonsolutions into a second such orbit. For each $x\in F^n$,
\[
 \rank_F\Phi(x)=\brank\Phi(x)
 =\begin{cases}r&\text{if }f(x)=0,\\ r+1&\text{otherwise}.\end{cases}
\]
The border cactus rank has the same value. The border ranks here are geometric.
\end{enumerate}
The construction works for all larger matrix sizes by padding.
\end{theorem}

\begin{theorem}[Optimal slice count]\label{thm:univ}
Every affine scheme of finite type over $K$ is isomorphic over $K$ to an affine-linear section as in Theorem~\ref{thm:main}, simultaneously for the two cones. For a presentation by a division-free arithmetic circuit of size $s$, one can take $r=O(s+1)$ by introducing gate coordinates. Among formats $m\times r\times r$ at threshold $r$, the least $m$ with this universality property is three.
\end{theorem}

For a branching program the original equations are recovered in their given coordinates. For a circuit, auxiliary coordinates give an isomorphic scheme by a graph embedding. Theorem~\ref{thm:contact} gives the exact maximum length of a finite intersection on a line meeting the invertible chart. Repeated squaring then gives an exponential obstruction to retaining the original coordinate.

\subsection{Relation to earlier work}

\paragraph{Universality.}
Reineke~\cite{Reineke} realizes projective varieties as quiver Grassmannians. Hille~\cite{Hille} treats related moduli problems at the level of schemes. For tensor rank, Schaefer and \v{S}tefankovi\v{c}~\cite[Corollaries 3.6 and 3.7]{SS} relate algebraic sets to minimum rank and to realization spaces up to stable equivalence. Shitov~\cite{Shitov} gives reductions between polynomial feasibility and rank problems over integral domains. The question here concerns the image of a specific ideal under substitution. Even specifying the correct set of parameters in every field extension leaves multiplicities undetermined.

Theorem~6.1 of \cite{GanzUnit} realizes arbitrary ideals using the unit tensor orbit closure in format $r\times r\times r$, with a quadratic side bound for branching programs and simultaneous control of grouped powers. Theorem~1.2 of \cite{GanzFive} gives linear side length for general division-free circuits on the original inputs using five slices. Its defining-degree result concerns equations for the entire five-slice variety. In the present construction the first dimension drops to three, and the only nonconstant slice has determinant one. Three slices and generic invertibility suffice for the contact bound. Keeping the other two slices constant sharpens it by two degrees. Our argument is independent of the constructions of those papers.

\paragraph{Equations and ranks.}
Strassen's commutation equations~\cite{Strassen} connect border rank to pairs of commuting matrices. The ideals of Segre secant varieties and matrix descriptions of small border rank are studied in \cite{LM,Friedland,LandsbergMichalek,Koiran,JLP}. The finite-scheme viewpoint in \cite{BBHilbert,BBCactus,Buczynski} distinguishes limits of reduced decompositions from spans of arbitrary finite schemes. We give a direct proof of the commutation equations for the latter, even at a singular first slice. Our use of these equations is local to a specified family. It gives generators after restriction without a presentation of either ambient ideal. General results on equations uniform in the format for fixed threshold, such as \cite{DK}, concern a different quantifier on $r$.

\paragraph{Path representations.}
We use the path model of algebraic branching programs associated with Nisan~\cite{Nisan}, with commuting variables and several outputs. Encoding path sums by linear matrices also occurs in determinantal representations, for instance \cite[\S3.2]{DeyGuo}. Here the entries of a unitriangular inverse appear together in a single commutator. The source and terminal vertices select two idempotents, which also allow a uniform change of basis over the quotient ring.

\paragraph{Further results.}
Proposition~\ref{cor:one-orbit} describes a smooth family containing the two orbits. In that family both cones cut out the same zero section. We prove stability under grouped tensor products, even after a particular projection back to three slices. Theorem~\ref{thm:double} treats symmetric matrix slices and separates ordinary rank, partially symmetric rank and their geometric border versions in small characteristic.

\section{Path polynomials in the commutation equations}\label{sec:main-proof}

\subsection{Geometric equations and restriction}

Let $K$ be the ground field and $k$ an algebraic closure. We write a tensor in
$K^3\otimes K^r\otimes K^r$ as a triple $(A,B,C)$ of matrices. The two
matrix factors act by the same change $D\mapsto UDV^{-1}$ on each slice,
where $U,V\in\mathrm{GL}_r$. In particular, on the open set $\det A\ne0$
we can replace the triple by $(I,A^{-1}B,A^{-1}C)$. The remaining action
on such normalized triples is simultaneous conjugation.

Over $k$, let $\Br_r$ be the reduced closure of sums of at most $r$
simple tensors. For $\Ca_r$ take the reduced closure of the union of
the affine cones over the linear spans of finite subschemes of length
at most $r$ in the Segre variety
$\mathbb P^2\times\mathbb P^{r-1}\times\mathbb P^{r-1}$.
The span of a scheme is defined by all ambient linear forms restricting
to the zero section on it. Reduced finite sets give
$\Br_r\subseteq\Ca_r$. Both cones are invariant under changes of bases.

If $Y$ is one of these geometric loci, $I(Y)$ is its vanishing ideal
over $k$. By its equations over $K$ we mean the contraction $I_K(Y)$
to the polynomial ring over $K$. For a polynomial map $\Phi$, the
notation $\Phi^*I(Y)$ denotes the ideal generated by the substituted
polynomials. In particular we do not take a radical after substitution.
We will prove the restriction statements both over $k$ and for the
equations over $K$. The same convention works with any extension field
in place of $K$.

The following form of Strassen's equations \cite{Strassen} will allow us
to read off ideal generators. See also \cite{Koiran,LandsbergMichalek}
for the role of commuting matrices in tensor rank and border rank.
The argument includes schemes whose spans have no invertible slice.

\begin{lemma}\label{lem:commutation}
The entries of
\[
 H(A,B,C)=B\operatorname{adj}(A)C-C\operatorname{adj}(A)B
\]
belong to $I_K(\Ca_r)$, hence to $I_K(\Br_r)$. The same assertion holds
for any three slices selected by linear contractions of a larger first
factor, with the other two factors still of dimension $r$.
\end{lemma}

\begin{proof}
Work over $k$. Let $Z$ be a nonempty finite scheme in the Segre variety
of length $\ell\le r$, with coordinate algebra $D$. The restriction to
$Z$ of the hyperplane bundle from each factor is trivial. Indeed $D$
is a product of Artinian local rings, over each of which an invertible
module is free. Choose trivializations and use their product for the
Segre hyperplane bundle. Restrictions of the three selected linear
forms from the first factor give $a,b,c\in D$, and the coordinates on
the other two factors give $u_i,v_j\in D$ for $1\le i,j\le r$.

An element of the cone over the span annihilates the kernel of the
restriction map from ambient linear forms to $D$. It therefore induces
a linear functional on the image of that map. Extend it to a functional
$\eta\colon D\to k$. The three slices of the element have entries
\[
 A_{ij}=\eta(u_i a v_j),\qquad B_{ij}=\eta(u_i b v_j),\qquad
 C_{ij}=\eta(u_i c v_j).
\]
In a basis of $D$, let $Y$ have columns $v_j$ and let $X$ have rows
given by the functionals $z\mapsto\eta(u_i z)$. Denote multiplication
by $a,b,c$ on $D$ by $M_a,M_b,M_c$. We have
\[
 A=XM_aY,\qquad B=XM_bY,\qquad C=XM_cY.
\]
Add zero columns to $X$, zero rows to $Y$ and a zero block to each
multiplication matrix to make them all $r$ by $r$. The three enlarged
multiplication matrices still commute.

The identity $\operatorname{adj}(ST)=\operatorname{adj}(T)\operatorname{adj}(S)$
holds even for singular matrices, by polynomial continuation from the
invertible pairs. Consequently
\[
 B\operatorname{adj}(A)C
 =\det(X)\det(Y)\,XM_b\operatorname{adj}(M_a)M_cY .
\]
The adjugate of $M_a$ commutes with each matrix commuting with $M_a$.
For example, this follows first for the adjugate of $M_a+tI$ by
inverting over $k(t)$, then by evaluating the polynomial identity at
$t=0$. The last display is thus symmetric in $b,c$. This proves
vanishing on every span, and taking the reduced closure proves the
lemma. The polynomials have coefficients in $K$ for contractions over
$K$.
\end{proof}

\subsection{An affine-linear family with one variable row in normal form}

Let $R=K[x_1,\ldots,x_n]$. An algebraic branching program is a finite
acyclic directed graph with a distinguished source and a list of output
vertices. Each edge carries an affine-linear form in $R$. At a vertex
take the sum over directed paths from the source of the products of
the edge labels, counting the empty path with weight one. Parallel
edges are allowed. Write $f=(f_1,\ldots,f_b)$ for the row of output
polynomials and $J=(f_1,\ldots,f_b)\subseteq R$. For an empty list we
adjoin a single identically zero output, so $b\ge 1$ in the construction.
The size $s$ counts the vertices, edges, input variables, output names
and the written terms of the edge labels.

Adjoin a new source $0$ with an edge of label one to the old source.
For each output, adjoin a distinct terminal vertex $t_j$ and an edge
of label one from that output to $t_j$. This preserves the values even
for repeated outputs or an output equal to the original source.
A dummy zero output can be represented by an unreachable terminal.
Adjoin one isolated vertex, and for each $i$ two new vertices $p_i,q_i$
joined only by an edge $p_i\to q_i$ with label $x_i$. For $v$ original vertices and $b\ge1$ original outputs the resulting count is $r=v+b+2n+2=O(s+1)$. We can add any further number of isolated
vertices if a larger size is desired.

Choose a topological ordering, with $0$ first. Let $N_{uv}$ be the sum
of the labels of all edges from $u$ to $v$, with the empty sum zero.
Define
\begin{equation}\label{eq:three-slices}
 \Phi(x)=(A,B,C),\qquad A=I-N,\qquad
 B=e_0e_0^{\mathsf T},\qquad C=\sum_{j=1}^{b}e_{t_j}e_{t_j}^{\mathsf T}.
\end{equation}
The map is an affine-linear closed embedding since $-A_{p_iq_i}=x_i$
for each $i$. The first slice is upper unitriangular. It gives full
rank in both matrix-factor flattenings. At the isolated vertex, the
source and any one terminal, the three diagonal entries of the triple
are respectively $(1,0,0),(1,1,0),(1,0,1)$. These vectors are
independent in every characteristic, so the first flattening also has
full rank. This proves conciseness throughout the family.

Since $N^r=0$, the inverse
\[
 L=A^{-1}=I+N+\cdots+N^{r-1}
\]
has polynomial entries. The $(u,v)$ entry of $N^d$ sums the weights
of the length-$d$ paths from $u$ to $v$, by the rule for matrix
multiplication. Thus $L_{0t_j}=f_j$. Also $Le_0=e_0$ and
$e_{t_j}^{\mathsf T}L=e_{t_j}^{\mathsf T}$ by the source and terminal
conditions. It follows that
\begin{equation}\label{eq:path-entries}
 H(A,B,C)=BLC-CLB=\sum_{j=1}^b f_j e_0 e_{t_j}^{\mathsf T}.
\end{equation}
Here $\det A=1$ and $CLB=0$. In particular all generators of $J$ are
restrictions of individual equations of Lemma~\ref{lem:commutation}.

For the reverse inclusion we need a change of basis over $R$.
First multiply on the left by $L$ to get $(I,B,LC)$. Form $S$ by
replacing each terminal column $e_{t_j}$ of the identity by $Le_{t_j}$
and putting the columns in the order consisting of the source, the
terminals, then all remaining vertices. Before reordering, the resulting
matrix is upper unitriangular. Thus $S$ and $S^{-1}$ have entries in
$R$. The operator $LC$ fixes each $Le_{t_j}$ and kills all nonterminal
standard vectors. The operator $B$ sends $Le_{t_j}$ to $f_je_0$, fixes
$e_0$ and kills the remaining standard vectors. With $m=r-1-b$ this gives
\begin{equation}\label{eq:normal-form}
 S^{-1}L\Phi(x)S=(I,P_f,Q),\qquad
 P_f=\begin{pmatrix}1&f&0\\0&0&0\\0&0&0\end{pmatrix},
 \qquad Q=\operatorname{diag}(0,I_b,0_m).
\end{equation}
Matrix operations on triples in this formula act on every slice.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Over any extension field, at every point with $f=0$ the triple
in \eqref{eq:normal-form} is diagonal. It has rank at most $r$ by
summing the $r$ diagonal contributions. Invertibility of $A$ gives
the lower bound $r$ even for geometric border rank, since matrix rank
at most $r-1$ is closed and contraction cannot increase rank. For
$f\ne0$ a basis change in the terminal block sends the row to
$(1,0,\ldots,0)$ and preserves $Q$. The new triple differs from the
diagonal one by a single simple tensor. By \eqref{eq:path-entries}
and Lemma~\ref{lem:commutation}, it lies outside $\Ca_r$. Thus
ordinary rank, geometric border rank and geometric border cactus rank
are all $r+1$ there. On the zero set the same three ranks are $r$,
since a matrix slice of a tensor in a length-$\ell$ span has rank at
most $\ell$ by the factorization in the lemma, and this bound passes
to the closure. The two displayed normal forms also give the orbit
assertions over each extension field.

For the ideal statement put $T_0=(I,P_0,Q)$ and define the polynomial
family
\[
 \widetilde{\Phi}(x)=L^{-1}S T_0 S^{-1}.
\]
It agrees with $\Phi$ modulo $J$, entry by entry. For every point over
$k$, $\widetilde{\Phi}$ is obtained by invertible matrix operations from a fixed
sum of $r$ simple tensors. Hence for every $g\in I(\Br_r)$ the
polynomial $g(\widetilde{\Phi}(x))$ is identically zero, because $k$ is infinite.
Substitution gives $g(\Phi(x))\in Jk[x_1,\ldots,x_n]$. Combining this
with \eqref{eq:path-entries} yields
\[
 Jk[x_1,\ldots,x_n]\ \subseteq\ \Phi^*I(\Ca_r)\
 \subseteq\ \Phi^*I(\Br_r)\ \subseteq\ Jk[x_1,\ldots,x_n].
\]
For $g$ defined over $K$, membership descends to $J$ by injectivity of
$R/J\to (R/J)\otimes_K k$. The equations realizing all $f_j$ already
have coefficients in $K$, which gives both equalities over $K$.
This argument does not require the $K$-points of the parameter space
to be dense. Moreover \eqref{eq:normal-form} reduces to an explicit
equivalence with $T_0$ over the full quotient ring $R/J$. Additional
isolated vertices only enlarge the final zero blocks of $P_f,Q$ and
the corresponding identity block of the first slice.
\end{proof}

\begin{remark}[Symmetries of the presentation]\label{rem:program-symmetries}
An isomorphism of programs preserving the source, permuting output
names and carrying the edge labels to each other by a variable
permutation extends to the enlarged graphs. Match the new terminals by
their names and the pairs $(p_i,q_i)$ by their variables. The extra
isolated vertices can be matched in a fixed order. In vertex-indexed
coordinates \eqref{eq:three-slices} then transforms by the induced
permutation on both matrix factors. This is independent of which
topological ordering is used to exhibit triangularity.
\end{remark}

\subsection{The two orbits and the zero section}

There is a geometric reason why a rank test on this family can retain
an arbitrary ideal. We describe the ambient space of the two normal
forms before restricting to the particular program. Let $\mathcal U$
denote the chart $\det A\ne0$. Identify it with
$\mathrm{GL}_r\times\operatorname{Mat}_r^2$ by sending $(A,B,C)$ to
$(A,P,Q)=(A,A^{-1}B,A^{-1}C)$. For $1+b+m=r$ as above, let
$\mathcal D$ be the open subvariety of
\[
 \operatorname{Gr}(1,r)\times\operatorname{Gr}(b,r)
 \times\operatorname{Gr}(m,r)
\]
of ordered triples $(E,F,G)$ with $K^r=E\oplus F\oplus G$,
interpreted over the field of each point. Write $\mathcal E,\mathcal F$
for the first two tautological bundles on $\mathcal D$.

\begin{proposition}\label{cor:one-orbit}
In $\mathcal U$, the reduced closure of the orbit of the nonzero-row
normal form under the two matrix factors is a smooth closed subvariety
$\mathcal W$ isomorphic to
\[
 \mathrm{GL}_r\times
 \operatorname{Tot}\bigl(\operatorname{Hom}(\mathcal F,\mathcal E)\bigr).
\]
Its zero section $\mathcal O_0$ is the orbit of $T_0$, closed in
$\mathcal U$ and of codimension $b$ in $\mathcal W$. The complement
of the zero section is a single orbit. Scheme-theoretically on this
chart, over $k$,
\[
 \mathcal W\cap\Br_r=\mathcal W\cap\Ca_r=\mathcal O_0 .
\]
The affine space \eqref{eq:three-slices} lies in $\mathcal W$ and
cuts out the ideal $J$ on the parameter space by intersection with
$\mathcal O_0$, or equivalently with its reduced closure in the full
tensor space. Orbits and closures here refer to algebraic varieties,
even over a finite field.
\end{proposition}

\begin{proof}
Take $\mathcal W$ to be the reduced closed locus in $\mathcal U$
given by
\[
 P^2=P,\qquad Q^2=Q,\qquad QP=0,\qquad
 \chi_P(t)=t^{r-1}(t-1),\qquad \chi_Q(t)=t^{r-b}(t-1)^b,
\]
where $\chi$ denotes the characteristic polynomial. The last two
identities impose ranks $1$ and $b$ on the idempotents in every
characteristic, since each idempotent splits its space as the direct
sum of its kernel and image.

Given a decomposition $(E,F,G)$, let $R_E,R_F$ be the associated
projections. Extend a map $d\colon F\to E$ to an endomorphism $D$ by
zero on $E\oplus G$. Put
\[
 P=R_E+D,\qquad Q=R_F .
\]
These satisfy the displayed conditions, and $A$ is a free invertible
matrix. This construction is regular. On Grassmannian charts, assemble
the local frames of $E,F,G$ as the columns of one matrix. Its determinant
is a unit on the direct-sum locus. Conjugating the block projections
and the block matrix for $d$ by this matrix gives the required
endomorphisms.

Conversely set
\[
 R_E=P-PQ,\qquad R_F=Q,\qquad R_G=I-R_E-R_F,\qquad D=PQ.
\]
The relations imply that the first three operators are pairwise
orthogonal idempotents summing to $I$. The images of $R_E$ and $P$
coincide since $R_EP=P$ and $PR_E=R_E$. Also $R_ED=D=D R_F$,
so $D$ is the extension by zero of a map from the image of $R_F$
to the image of $R_E$. Taking the three images defines a regular
map to $\mathcal D$. Indeed, for each matrix of constant rank $a$,
choose $a$ columns and $a$ rows forming an invertible minor. The
chosen columns give a local frame and multiplication on the right
by the inverse minor puts it in Grassmannian coordinates. These opens
cover and the resulting subspaces agree on overlaps. In these frames
the entries of the restricted map $d$ are regular as well. The
formulas are mutually inverse and defined over $K$.

The base $\mathcal D$ is smooth and geometrically irreducible as a
nonempty open subset of a product of Grassmannians. The same holds for
$\mathcal W$ by the bundle description. Under the two matrix actions
$A$ changes to $UAV^{-1}$ while $(P,Q)$ changes by conjugation by $V$.
We may therefore prescribe $A$ independently and choose a basis
adapted to $E,F,G$. The two possibilities for $d$ are the zero map
and a nonzero row, each a single orbit under basis changes. Since
$b\ge1$, the latter is dense. The zero section is closed in
$\mathcal W$, hence in $\mathcal U$, and its codimension is the
bundle rank $b$.

For the scheme assertion, restriction to $\mathcal W$ gives
\[
 H(A,B,C)=\det(A)\,A(PQ-QP)=\det(A)\,A D .
\]
The entries of this matrix generate the ideal of the zero section.
Indeed the left factor is invertible and, in the local frames above,
the entries of $D$ generate precisely the ideal of the $b$ coordinates
of $d$. By Lemma~\ref{lem:commutation} the restricted ideal of $\Ca_r$
therefore contains that ideal. Conversely $\mathcal O_0$ is reduced
and consists of tensors of rank $r$, so the restricted ideal of
$\Br_r$ vanishes on it scheme-theoretically. The inclusion
$\Br_r\subseteq\Ca_r$ proves both equalities.

Finally \eqref{eq:normal-form} verifies the defining relations on the
family, and \eqref{eq:path-entries} identifies the resulting ideal of
the zero section with $J$ over $K$. An orbit closed in $\mathcal U$
is the intersection of its reduced closure with this open chart, so
passing to the closure changes nothing along the family.
\end{proof}

\section{Universal sections and products}\label{sec:universal}

\subsection{The number of slices}

\begin{proof}[Proof of Theorem~\ref{thm:univ}]
Write the given scheme as $\Spec K[x_1,\ldots,x_n]/(g_1,\ldots,g_c)$.
A finite list exists by the Hilbert basis theorem. One could already
apply Theorem~\ref{thm:main} by writing out monomials as separate paths.
For the size assertion, take a division-free circuit with inputs, constants,
binary additions, subtractions and multiplications. Count inputs, gates,
wires and output names. Introduce a variable $y_i$ for each noninput
gate, including constants, in topological order. Its equation is
\[
 y_i-h_i(x,y_1,\ldots,y_{i-1})=0 ,
\]
where $h_i$ is a constant or a single gate operation on its operands.
Adjoin the equation that each designated output vanishes, using the
corresponding gate or input variable. Denote the ideal so obtained by $J'$.

The substitution of the computed polynomials for $y_i$ induces
\[
 K[x,y]/J'\ \longrightarrow\ K[x]/(g_1,\ldots,g_c).
\]
In the source quotient, induction on $i$ identifies every $y_i$ with
the polynomial computed at that gate. Thus the inclusion on $x$
induces a map in the other direction, and both composites are the
identity. This also treats the zero ring and retains all nilpotents.

Represent each monomial of each gate or output equation by a separate
path of length one or two to its own equation's terminal. A constant
is an edge with a constant label. A quadratic term uses a private
intermediate vertex and one factor on each edge. Sharing the source
introduces no paths between different equations. This program has
size $O(s+1)$, even for a circuit that reuses a gate many times.
Theorem~\ref{thm:main} now gives the required section because the map
onto its affine-linear image is an isomorphism.

For minimality, consider a pair $(A,B)$ over $k$. The conditions that
$A$ be invertible and that $A^{-1}B$ have distinct eigenvalues define
a nonempty open set. Normalize $A$ to the identity and diagonalize
$A^{-1}B$. This gives rank at most $r$ on a dense open set, so the
reduced border rank cone is the full space. The border cactus cone
contains it. The same conclusion for one slice is immediate from matrix
rank. Every affine-linear section in either format is therefore an
affine space, which excludes, for example, the double point.
\end{proof}

For each fixed pair $(r,b)$ the two orbits in the construction depend
only on these integers. In particular any finite list of affine schemes
can be represented by sections of the \emph{same} orbit closure. Choose
presentations, append zero outputs to equalize $b$, and use isolated
vertices to equalize $r$. Proposition~\ref{cor:one-orbit} then applies to
all the resulting embeddings.

\subsection{An embedded point in a two-orbit family}

Consider the ideal $J=(x^2,xy)$ in $K[x,y]$. The program in
Figure~\ref{fig:paths} gives an embedding with just four vertices.
The input variables can already be recovered from the labels, and a
vertex outside the source and terminal set supplies the third independent
diagonal vector. Thus no extra vertices are needed in this example.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.38\linewidth}
\centering
\begin{tikzpicture}[>=Stealth,thick,vert/.style={draw=blue!55!black,fill=blue!4,circle,minimum size=8mm,inner sep=1pt},every edge/.style={draw,->}]
\node[vert] (s) at (0,0) {$0$};
\node[vert] (a) at (1.75,0) {$1$};
\node[vert,fill=teal!10] (b) at (3.65,.88) {$t_1$};
\node[vert,fill=teal!10] (c) at (3.65,-.88) {$t_2$};
\path (s) edge node[above] {$x$} (a)
(a) edge node[above left] {$x$} (b)
(a) edge node[below left] {$y$} (c);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.60\linewidth}
\[
 A=\begin{pmatrix}1&-x&0&0\\0&1&-x&-y\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \quad\begin{aligned}B&=E_{11},\\ C&=E_{33}+E_{44}.\end{aligned}
\]
\end{minipage}
\caption{The two paths share their first edge. The source and terminal
projectors select the entries $x^2$ and $xy$ of $A^{-1}$. Matrix indices
on the right start at one.}\label{fig:paths}
\end{figure}

Equation~\eqref{eq:path-entries} and the basis change
\eqref{eq:normal-form} apply directly. The underlying rank-four set is
the line $x=0$, and all its points are equivalent. In the coordinate
ring of the intersection the nonzero class of $x$ has annihilator
$(x,y)$, since $hx\in x(x,y)$ precisely when $h\in(x,y)$.
This records an embedded point at the origin. At every other point of
the line, $y$ is a unit in the local ring and the ideal is simply $(x)$.
The tangent space at the origin has dimension two, even though the
reduced line has tangent dimension one. More generally the tangent
space at any rational solution $a$ of Theorem~\ref{thm:main} consists
of the vectors $v$ with $df_j(a)v=0$ for every $j$, by substitution
of $a+\varepsilon v$ modulo $\varepsilon^2$.

\subsection{Grouped products and a projection to three slices}

For a tensor product of triples, group the first factors together and
do likewise for the two matrix factors. The resulting slices are
Kronecker products indexed by words in three letters. The next result
works with independent or shared parameters. It includes the diagonal
specialization to tensor powers, as in the different format of
\cite[Theorem~6.1]{GanzUnit}.

\begin{proposition}\label{prop:grouped}
Let $T_i=(A_i,B_i,C_i)$, $1\le i\le a$, be families from
Theorem~\ref{thm:main}, with $a\ge1$, matrix sizes $r_i$ and output
ideals $J_i$. Allow polynomial substitutions into a common polynomial
ring $R$ over $K$ and write $J_i$ also for the resulting ideals.
Put $q=\prod_i r_i$ and $J_*=\sum_i J_i$.
For the grouped tensor product $T$ in format $3^a\times q\times q$,
both reduced cones at threshold $q$ pull back to $J_*$ over $K$, and
to its extension over $k$. The same holds for the following three
linear contractions of its first factor:
\[
 A_*=\bigotimes_i A_i,\qquad
 B_*=\sum_i A_1\otimes\cdots\otimes B_i\otimes\cdots\otimes A_a ,
 \qquad
 C_*=\sum_i A_1\otimes\cdots\otimes C_i\otimes\cdots\otimes A_a .
\]
In particular, taking any positive grouped power of a single family
and making these contractions preserves the original ideal.
\end{proposition}

\begin{proof}
Use the left and right operations of \eqref{eq:normal-form} in each
factor. Their tensor products send the three displayed slices to
\[
 I,\qquad \sum_i P_{f^{(i)}}^{(i)},\qquad \sum_i Q_i^{(i)} ,
\]
where a superscript $(i)$ on a matrix means it acts on the $i$th
factor alone. Operators in different positions commute. The
commutator is therefore the sum of the individual commutators acting
in their own positions. The latter have just the source-to-terminal
entries $f^{(i)}_j$. An entry between two multi-indices differing only
in position $i$, from its source row to terminal column $j$, selects
exactly $f^{(i)}_j$. This avoids any division by $a$, even when the
factors and variables coincide.

To see that these entries belong to the claimed pullbacks, write the
normalizing operations as $D\mapsto UDV$ so that $UA_*V=I$.
Then $A_*^{-1}=VU$ and $\det A_*=1$. The normalized commutator equals
$U H(A_*,B_*,C_*)V$. Lemma~\ref{lem:commutation} applies both to the
three contractions of $T$ and to the triple on its own. It gives the
required inclusions of $J_*$ in the two border cactus pullbacks.

Modulo $J_*$ each normalized factor is a constant diagonal triple.
The grouped product is consequently diagonal in the two grouped
matrix factors, so it is a sum of $q$ simple tensors, as is its
projection with zero terms allowed. Applying the inverse polynomial
operations to these constant tensors gives families congruent to the
original ones modulo $J_*$. The argument of Theorem~\ref{thm:main}
applied over $k$ and then contracted to $K$ proves the reverse
inclusions for border rank. This proves the equalities for all four
pullbacks.
\end{proof}

The maps in Proposition~\ref{prop:grouped} are generally polynomial.
The assertion is about inverse-image ideals. The affine-linear
embeddings used for universality are those of Theorem~\ref{thm:main}.

\section{Classification of finite sections by lines}\label{sec:contact}

The size of a realization can depend on whether one is allowed to
introduce gate coordinates. To quantify this dependence, we study
affine lines meeting the open set of triples with an invertible slice.
For a finite intersection on such a line, a single entry of Strassen's commutation equations
bounds the length of the whole intersection, including contributions
from the points outside the open set. Conversely, every finite subscheme
of the parameter line within this length bound is realized, with its
given embedding in the line, over the original field whenever $r\ge 2$.

\begin{lemma}[The invertible slice chart]\label{lem:pair-chart}
Over $k$, suppose $A$ is invertible. For $T=(A,B,C)$ we have
\[
 T\in\Br_r\quad\Longleftrightarrow\quad T\in\Ca_r\quad\Longleftrightarrow\quad
 (A^{-1}B)(A^{-1}C)=(A^{-1}C)(A^{-1}B).
\]
\end{lemma}

\begin{proof}
The inclusion $\Br_r\subseteq\Ca_r$ and
Lemma~\ref{lem:commutation} give the forward implications.
For the converse, multiply on the left by $A^{-1}$ and put
$X=A^{-1}B$, $Y=A^{-1}C$. We give the density argument for commuting
pairs over an algebraically closed field of arbitrary characteristic.
See Motzkin and Taussky~\cite{MotzkinTaussky} and
Gerstenhaber~\cite{Gerstenhaber} for the classical commuting variety
results and Friedland~\cite[proof of Theorem~3.2]{Friedland} for the
application to tensors of format $3\times 3\times 3$.

First suppose $Y$ has a cyclic vector $v$, so that
$v,Yv,\ldots,Y^{r-1}v$ is a basis. Write $Xv=p(Y)v$ with $\deg p<r$.
Since $X$ commutes with $Y$, the equality holds with $v$ replaced by
each vector of this basis, and $X=p(Y)$. Choose a diagonal matrix $D$
with distinct diagonal entries and set $Y_u=(1-u)Y+uD$.
The characteristic polynomial of $Y_u$ has nonzero discriminant
at $u=1$, so on a dense open set of $u$ the triple
$(I,p(Y_u),Y_u)$ is simultaneously diagonalizable. It has rank at most
$r$ there. Closedness of $\Br_r$ gives $(I,X,Y)\in\Br_r$ at $u=0$.

For arbitrary $Y$ commuting with $X$, put $X$ in Jordan form. Construct
$Z$ by retaining the nilpotent part of each block and choosing a
different eigenvalue for every block. Then $Z$ commutes with $X$ and
has a cyclic vector. Indeed, each block is cyclic, and the powers of
distinct linear factors defining the blocks are pairwise coprime, so
the sum of their cyclic vectors is cyclic by the Chinese remainder
theorem. For this vector $w$ and $Y_t=(1-t)Y+tZ$, the determinant of
the columns $w,Y_tw,\ldots,Y_t^{r-1}w$ is nonzero at $t=1$.
Hence $Y_t$ is generically cyclic and always commutes with $X$.
The first part applies for a dense open set of $t$, and specialization
at $t=0$ finishes the proof.
\end{proof}

\begin{theorem}[Sharp length bound and converse]\label{thm:contact}
Let $\ell(x)=(A(x),B(x),C(x))$ be an affine line of triples of
$r\times r$ matrices. Suppose that some constant linear combination
of the slices over $k$ has determinant nonzero as a polynomial in $x$.
Then either the entire line lies in both $\Br_r$ and $\Ca_r$, or
each of the two scheme-theoretic intersections has length at most
$r+1$. 
Conversely, fix $r\ge 2$ and a nonzero polynomial $g\in K[x]$ of
degree at most $r+1$. There is an affine line defined over $K$ with
$\det A(x)=1$ and
\[
 \ell^* I(\Br_r)=\ell^* I(\Ca_r)=(g)\quad\text{in }k[x],
\]
with the same equality for equations over $K$. When $r\ge 4$, the line can be chosen to consist entirely of concise
tensors. For $g=x^{r+1}$ this holds already for $r\ge 3$.
\end{theorem}

\begin{proof}
Lengths can be computed after extending scalars to $k$. Both cones
are invariant under invertible changes of slice coordinates, so we
may take $\det A(x)\ne 0$ in $k[x]$. Each entry of
\[
 B(x)\operatorname{adj}(A(x))C(x)
 -C(x)\operatorname{adj}(A(x))B(x)
\]
has degree at most $r+1$ and belongs to both pullbacks by
Lemma~\ref{lem:commutation}. If every entry vanishes identically,
Lemma~\ref{lem:pair-chart} puts a dense open subset of the line in
$\Br_r$, hence the entire line lies in both cones. In the other case
choose a nonzero entry $h$. Each intersection ring is a quotient of
$k[x]/(h)$, of dimension $\deg h$ over $k$. This gives the bound even
at parameters where the chosen first slice is singular.

For the converse let $E_{ij}$ be the matrix units,
$N=\sum_{i=1}^{r-1}E_{i,i+1}$, and write $e_i$ for the standard
column vectors. Set
\[
 A=I-xN,\qquad v=e_1+xe_r,\qquad B=e_1u^{\mathsf T},
 \qquad C=ve_r^{\mathsf T},
\]
where $u$ is a column of affine-linear polynomials to be chosen.
The entry $A_{12}=-x$ makes the map an embedding. We have
$\det A=1$, $L=A^{-1}=\sum_{j=0}^{r-1}x^j N^j$, and
\[
 q=Lv,\qquad q_1=1+x^r,\qquad q_i=x^{r+1-i}\quad(2\le i\le r).
\]
Using $Le_1=e_1$ and $e_r^{\mathsf T}e_1=0$ gives
\begin{equation}\label{eq:line-scalar}
 BLC-CLB=(u^{\mathsf T}q) E_{1r}.
\end{equation}
The polynomials $q_i$ and $xq_i$ span all polynomials of degree at
most $r+1$. Indeed $q_r,\ldots,q_2$ give $x,\ldots,x^{r-1}$, and
\[
 1=q_1-xq_2,\qquad x^r=xq_2,\qquad x^{r+1}=xq_1-q_r .
\]
Choose $u$ so that $u^{\mathsf T}q=g$. Equation~\eqref{eq:line-scalar}
places $g$ in both pullback ideals.

To prove the other inclusion even at multiple roots, first let $u$
vary freely, with entries $u_i=a_i+b_i x$ for independent parameters
$a_i,b_i$. In the polynomial ring $k[a_1,\ldots,a_r,b_1,\ldots,b_r,x]$
the polynomial $G=u^{\mathsf T}q$ generates a prime ideal. Indeed,
the invertible linear change of coordinates
$(a_1,b_2)=(t,w-t)$ makes the coefficient of $t$ equal to
$q_1-xq_2=1$. The quotient by $G$ is therefore a polynomial ring in
the remaining coordinates. For any $F\in I(\Br_r)$ the polynomial
$F(A,B,C)$ in the full set of parameters vanishes wherever $G=0$ by
\eqref{eq:line-scalar} and Lemma~\ref{lem:pair-chart}. It belongs to
$(G)$, as one sees by eliminating $t$ and using that $k$ is infinite.
Specializing the parameters to the coefficients of any chosen $u$
proves $F(A,B,C)\in(g)$. This reasoning applies to all equations
of $\Ca_r$ since $I(\Ca_r)\subseteq I(\Br_r)$. For equations over
$K$ the divisibility descends by polynomial division in $K[x]$.

It remains to verify conciseness. Since $A$ is invertible, it suffices
that $A,B,C$ be linearly independent at each geometric parameter.
For $r\ge 3$, the second row of $A$ is nonzero whereas those of $B,C$
are zero. For $x\ne 0$, the last row of $C$ is nonzero whereas that
of $B$ is zero. At $x=0$ we have $C=E_{1r}$. Thus it suffices to
arrange $u_2(0)=1$ and $u(x)\ne 0$ for every $x$.

For $r\ge 4$, adding a constant multiple of $e_2-xe_3$ to $u$
preserves $u^{\mathsf T}q$ and allows us to impose $u_2(0)=1$.
Now $u_2$ has at most one zero, necessarily in $K$ if it exists.
Adding a constant multiple of $e_3-xe_4$ preserves both
$u^{\mathsf T}q$ and $u_2$ and allows us to make $u_3$ equal to one
at that zero. Finally, for $g=x^{r+1}$ and any $r\ge 3$ the choice
\[
 u=xe_1-e_r+e_2-xe_3
\]
satisfies $u^{\mathsf T}q=x^{r+1}$ and $u_2=1$.
\end{proof}

\begin{corollary}[Repeated squaring]\label{cor:squaring}
Suppose a three-slice affine-linear embedding of the original input
line pulls back either ideal to $(x^{2^m})$, where $m\ge 1$. If a
linear combination of its slices is generically invertible, then
$r\ge 2^m-1$. For $m\ge 2$ equality is attained for both ideals
simultaneously on a line consisting entirely of concise tensors.
\end{corollary}

\begin{proof}
The quotient by $(x^{2^m})$ has length $2^m$. Apply
Theorem~\ref{thm:contact}, taking $r=2^m-1$ in the example for equality.
\end{proof}

Computing $x^{2^m}$ takes $m$ squarings. Thus even polynomial side
length in the circuit size is impossible for all circuits on their
original inputs under the generic invertibility hypothesis. The five-slice construction of
\cite[Theorem~1.2]{GanzFive} gives linear side length on the original
inputs over algebraically closed fields. In three slices, introducing
$y_1,\ldots,y_m$ and imposing
\[
 y_i-y_{i-1}^2=0\quad(1\le i\le m),\qquad y_m=0,\qquad y_0=x
\]
presents the same scheme in a larger parameter space at linear cost
by Theorem~\ref{thm:main}. The line bound leaves open the case of
three-slice lines whose entire slice span is singular at the generic
point.

\subsection{When only the first slice varies}

The first family in this paper has constant $B,C$. In that situation
two degrees in the general length bound can be saved, and again the
answer is exact.

\begin{proposition}\label{prop:fixed}
Suppose $\det A(x)$ is not identically zero on a line $(A(x),B,C)$
with $B,C$ constant. If the intersection with either cone is finite,
both lengths are at most $r-1$. Conversely, for $r\ge 2$ every nonzero
$g\in K[x]$ of degree at most $r-1$ occurs as the generator of both
pullbacks on such a line with $\det A=1$ and constant rank-one
$B,C$. For $r\ge 3$ these lines consist of concise triples.
\end{proposition}

\begin{proof}
In the proof of Theorem~\ref{thm:contact} the entries of $H$ now
have degree at most $r-1$. For the converse, keep its shift $N$ and
$A=I-xN$, and put
\[
 B=e_1u^{\mathsf T},\qquad C=e_re_r^{\mathsf T},\qquad
 u=(u_1,\ldots,u_r)^{\mathsf T}\in K^r.
\]
Then $H=(\sum_{i=1}^r u_i x^{r-i})E_{1r}$. Choose $u$ to give $g$.
With the $u_i$ regarded as independent variables, the scalar equation
eliminates $u_r$. By Lemma~\ref{lem:pair-chart} every substituted
equation of $\Br_r$ vanishes on the resulting graph. Division by the
monic linear equation in $u_r$ has zero remainder over $k$ and
specialization gives divisibility by $g$, as in
Theorem~\ref{thm:contact}. This proves both ideal equalities, also
over $K$. The first and last rows support the two nonzero rank-one
matrices separately. When $r\ge3$ an intermediate row of $A$ is
nonzero, proving independence. Invertibility gives the remaining
flattening ranks.
\end{proof}

For $g=x^{r-1}$ these constant matrices are precisely the disjoint
projectors $E_{11},E_{rr}$ of a single path. In particular the example
in the introduction attains this sharper bound.

\section{Symmetric matrix slices}\label{sec:double}

A simultaneous left and right action can be converted into congruence by
doubling the matrix size. For the sections of Theorem~\ref{thm:main},
doubling preserves the ideal and changes the rank jumps. The exact rank
with symmetric summands has a further dependence on the characteristic.

Let $V=K^m$. Inside $K^3\otimes V\otimes V$ take the subspace fixed by
interchange of the last two factors. We use the notation
\[
 u^2=u\otimes u,\qquad [u,v]=u\otimes v+v\otimes u .
\]
These are tensors, so the second expression can be nonzero in
characteristic two. The partially symmetric rank counts summands of the
form $a\otimes u^2$ with $a\in K^3$ and $u\in V$
(cf.~\cite[Definition~1.1]{GOV}). We use this definition directly in the
fixed subspace, even when passage to quadratic polynomials would lose
information.

Write $\Br^{\rm ps}_q$ and $\Ca^{\rm ps}_q$ for the reduced border and
border cactus cones defined using these summands. The projective variety
of summands is the Segre--Veronese variety of bidegree $(1,2)$. Its
inclusion in the ordinary Segre variety is a closed immersion, since on
the projective factors it is the product of the identity with the
diagonal map. Thus finite schemes in it retain their length and span
in the larger ambient space. In particular,
\begin{equation}\label{eq:ps-inclusions}
 \Br^{\rm ps}_q\subseteq \Br_q\subseteq \Ca_q,\qquad
 \Br^{\rm ps}_q\subseteq \Ca^{\rm ps}_q\subseteq\Ca_q .
\end{equation}
Here ordinary cones are in the full tensor space of matrix size $m$.
We use the corresponding geometric ranks for the four cones. In identities of ideals over $k$, $J$ denotes its extension to $k[x_1,\ldots,x_n]$.

\begin{theorem}[Symmetric slices and exact ranks]\label{thm:double}
Take the section $\Phi=(A,B,C)$ of Theorem~\ref{thm:main} with $b\ge 1$
outputs and $r\ge b+2$, including at least one spare coordinate.
Put $m=2r$ and define
\[
 D'=\begin{pmatrix}0&D\\ D^{\mathsf T}&0\end{pmatrix},
 \qquad \Psi=(A',B',C').
\]
Then $\Psi$ is an affine-linear embedding with concise values and
$\det A'=(-1)^r$. The pullback ideals satisfy
\begin{equation}\label{eq:ps-ideals}
 \Psi^*I(\Br_m)=\Psi^*I(\Ca_m)
 =\Psi^*I(\Br^{\rm ps}_m)=\Psi^*I(\Ca^{\rm ps}_m)=J .
\end{equation}
Over every extension field, the zero set of $f$ and its complement
each map into a single simultaneous congruence orbit when nonempty.
For a point of the parameter space over that field let $\epsilon=0$
if $f=0$ there and $\epsilon=1$ otherwise. The ranks of its image are
\[
\begin{array}{lc}
 \text{rank notion} & \text{value}\\ \hline
 \text{each of the four geometric border ranks} & m+\epsilon\\
 \text{ordinary tensor rank} & m+2\epsilon\\
 \text{partially symmetric rank in characteristic different from two}
     & m+2\epsilon\\
 \text{partially symmetric rank in characteristic two} & m+3 .
\end{array}
\]
\end{theorem}

\begin{proof}
The upper right blocks recover $\Phi$, which proves the embedding
assertion and independence of the three slices. Interchanging the two
blocks of columns of $A'$ gives $\operatorname{diag}(A,A^{\mathsf T})$.
This proves the determinant formula and the remaining conciseness
assertions. For invertible $U,W$, put $G=\operatorname{diag}(U,W^{\mathsf T})$.
Then
\[
 (UDW)'=G D' G^{\mathsf T}.
\]
In particular the normal form~\eqref{eq:normal-form} and the further
normalization of any nonzero output row give the asserted congruences.

\smallskip
\noindent\textbf{Border lower bounds and the output equations.}
The upper right block of
\[
 B'(A')^{-1}C'-C'(A')^{-1}B'
\]
is $BA^{-1}C-CA^{-1}B$. Its source-to-sink entries are the outputs.
Clearing the determinant as in Lemma~\ref{lem:commutation} costs only a
constant unit here. Consequently $J\subseteq\Psi^*I(\Ca_m)$.
The same inclusion holds for the other three ideals by
\eqref{eq:ps-inclusions}. In particular, if $\epsilon=1$, all four
border ranks exceed $m$. In all cases the invertible first slice forces
border cactus rank at least $m$, since a slice of a tensor spanned by a
scheme of length $q$ factors through a vector space of dimension $q$
as in Lemma~\ref{lem:commutation}, and the matrix rank bound is closed.

\smallskip
\noindent\textbf{Normal forms and upper bounds.}
Set
\[
 \alpha=(1,1,0),\quad \beta=(1,0,1),\quad
 \gamma=(0,1,0),\quad \delta=(1,0,0).
\]
The first three vectors are independent over every field.
Use pairs of basis vectors $x,y$ for the source, $z,w$ for the first
sink, $z_j,w_j$ for the other sinks, and $u_i,v_i$ for the remaining
coordinates. In each pair the first vector is in the first copy of
$K^r$ and the second in the other copy. Suppress the tensor product
between a coefficient vector and a matrix. The doubled normal form is
\begin{equation}\label{eq:double-normal}
 \alpha[x,y]+\beta[z,w]+\epsilon\gamma[x,w]
 +\beta\sum_{j=2}^b[z_j,w_j]
 +\delta\sum_{i=1}^{r-b-1}[u_i,v_i].
\end{equation}
In the algebraic one-parameter family
\[
 \frac{(u+t v)^2-u^2}{t}=[u,v]+t v^2
\]
the right side is regular at $t=0$. Thus two squares suffice in the
limit for each pair. When $\epsilon=1$, apply the formula to the ordered
pairs $(x,y),(w,z),(x,w)$ with respective coefficients
$\alpha,\beta,\gamma$. Only five squares occur, since the two terms
in $x^2$ combine. The other $r-2$ pairs use two squares each. These
families, taken with the same parameter over an algebraic closure, give
partially symmetric border rank at most $m+\epsilon$. This proves all
four border rank formulas by~\eqref{eq:ps-inclusions}.

\smallskip
\noindent\textbf{Reverse ideal inclusion.}
Before any division by an output, the polynomial congruence induced by
\eqref{eq:normal-form} gives a constant tensor modulo $J$, namely
\eqref{eq:double-normal} with $\epsilon=0$. Apply the inverse polynomial
congruence to that constant tensor over the whole parameter space.
The resulting polynomial family lies in $\Br^{\rm ps}_m$ by the
two-square limits and agrees with $\Psi$ modulo $J$. Every geometric
equation of $\Br^{\rm ps}_m$ vanishes identically on the polynomial
family over the infinite algebraic closure. Hence its restriction to
$\Psi$ belongs to the extended output ideal. Contracting to the base
field recovers $J$ for equations over $K$, since field extension is
faithfully flat and the output equations already come from the
commutator over $K$. This proves~\eqref{eq:ps-ideals} without taking a
radical of any pullback.

\smallskip
\noindent\textbf{Ordinary rank.}
Expanding the brackets in~\eqref{eq:double-normal} gives the upper
bound $m+2\epsilon$. If $\epsilon=0$, the invertible slice suffices for
the lower bound. Suppose $\epsilon=1$. We use a two-step substitution
argument, in the spirit of layer reduction~\cite[Appendix~B]{AFT}.
In an arbitrary decomposition into $p$ ordinary simple tensors, the
second-factor vectors span $V$ by conciseness. Select two whose
projections onto $\langle y,z\rangle$ along the other basis vectors
are independent. Quotient the second factor by the span of these two
selected vectors, killing at least two terms. Denote images by bars.
The images of all basis vectors except $y,z$ form a basis of the quotient.

Flatten the resulting tensor on the third factor. The columns indexed
by the pairs outside $x,y,z,w$ are independent, supported on the
corresponding remaining second-factor coordinates. Project the second
factor further onto $\langle\bar x,\bar w\rangle$ along those remaining
coordinates, writing $\widetilde y,\widetilde z$ for the projections of
$\bar y,\bar z$. The columns at $x,w,y,z$ now read
\[
 \alpha\otimes\widetilde y+\gamma\otimes\bar w,\quad
 \beta\otimes\widetilde z+\gamma\otimes\bar x,\quad
 \alpha\otimes\bar x,\quad \beta\otimes\bar w .
\]
The $\gamma$ components force the coefficients of the first two columns
in any relation to vanish. The last two are independent. It follows
that the flattening before this further projection has rank $m$.
Since at most $p-2$ summands survived the quotient, $p\ge m+2$.

\smallskip
\noindent\textbf{Partially symmetric rank.}
In characteristic different from two the identity
$[u,v]=((u+v)^2-(u-v)^2)/2$ gives the ordinary upper bound using
symmetric summands. Now suppose the characteristic is two. A decomposition
$\sum_{\ell=1}^p a_\ell\otimes h_\ell^2$ gives a $3$ by $p$ matrix
$E$ of coefficient columns $a_\ell$ and an $m$ by $p$ matrix $F$ of
columns $h_\ell$. By conciseness these have ranks $3$ and $m$.
All three slices have zero diagonal, so
\[
 E(F^{[2]})^{\mathsf T}=0 ,
\]
where $F^{[2]}$ squares each entry. Squaring the minors shows that
$F^{[2]}$ still has rank $m$ over any field of characteristic two.
Thus $p\ge m+3$.

For the matching upper bound, consider a sum $H$ of $d\ge 1$ brackets
on disjoint basis pairs. There exists a basis $e_1,\ldots,e_{2d}$ of
their span, beginning with any one designated ordered pair, such that
\begin{equation}\label{eq:char-two-squares}
 H=\sum_{i<j}[e_i,e_j]
   =\left(\sum_i e_i\right)^2+\sum_i e_i^2 .
\end{equation}
For $d=1$ this is immediate. For the induction, call the designated
pair $u,v$ and choose a basis $g_1,\ldots,g_{2d-2}$ for the remaining
pairs with the asserted property. Use $u,v$ followed by $g_i+u+v$.
In the sum of brackets among the shifted vectors the extra terms are
$(2d-3)\sum_i[g_i,u+v]$, since $[u+v,u+v]=0$. The brackets between
$u,v$ and the shifted vectors add $\sum_i[g_i,u+v]$, cancelling these
terms. This proves~\eqref{eq:char-two-squares}.

For $\epsilon=0$, group the pairs by $\alpha,\beta,\delta$ and apply
\eqref{eq:char-two-squares} to the three nonempty groups. This uses
$m$ basis squares and three further squares. For $\epsilon=1$, use
$\gamma=\alpha+\delta$ to regroup~\eqref{eq:double-normal} as
\[
 \alpha[x,y+w]
 +\beta\left([z,w]+\sum_{j=2}^b[z_j,w_j]\right)
 +\delta\left([x,w]+\sum_{i=1}^{r-b-1}[u_i,v_i]\right).
\]
Apply~\eqref{eq:char-two-squares} separately, designating the first
displayed pair in each group. The three basis lists have total length
$m+2$. The first and third share $x$, and the second and third share
$w$. Combining coefficient vectors on the repeated squares leaves at
most $m$ basis squares, plus one sum square per group. This proves the
upper bound $m+3$ over the original field.
\end{proof}

In particular every affine scheme of finite type obtained by the
three-slice construction is also a section of each of the four reduced
cones in~\eqref{eq:ps-ideals}, using symmetric matrix slices and doubling
the side length. In characteristic two the scheme is detected by the
border ranks even though the exact partially symmetric rank is constant.

\section{What the section determines}

The constructions separate three features of a presentation. The number
of slices controls whether nontrivial sections can occur at all. The
choice of coordinates affects the matrix size. The choice of rank
affects which part of a family can be distinguished by decomposition
length. For clarity, the results for square matrix slices are collected
below. Here $s$ includes the inputs and outputs and $m$ denotes matrix
size in the indicated format.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l X l@{}}
\toprule
Format & Scope & Conclusion\\
\midrule
$2\times m\times m$ & Threshold $m$ for either reduced cone & Full space\\[3pt]
$3\times m\times m$ & Branching program, original inputs & $m=O(s+1)$\\[3pt]
$3\times m\times m$ & Circuit with gate coordinates & $m=O(s+1)$\\[3pt]
$3\times m\times m$ & Finite line section meeting the invertible chart & Length $\le m+1$\\[3pt]
$3\times m\times m$ & Only the first slice varies and it is generically invertible, finite intersection & Length $\le m-1$\\[3pt]
$3\times 2r\times 2r$ & Symmetric doubling at threshold $2r$ & Four equal pullbacks\\
\bottomrule
\end{tabularx}
\end{center}

Two questions remain particularly close to the construction. If the
slice span at the generic point of a line consists entirely of singular
matrices, how large can a finite intersection be? The argument by
commuting pairs no longer applies. And for the original, undoubled
family, how small can the side length be for a prescribed ideal with
several generators when the last two slices are fixed? On a line,
Proposition~\ref{prop:fixed} answers this by degree. In higher dimension
the shared paths of a branching program can represent several
generators simultaneously, and a degree bound alone does not measure
the amount of sharing.

\end{document}